\documentclass[11pt,a4paper]{article}
\usepackage[inner=26mm,outer=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={How many critical points can a spherical harmonic have?},pdfauthor={},pdfsubject={Numbers of extrema and saddles of spherical harmonics}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\theoremstyle{remark}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}\newcommand{\dd}{\,\mathrm d}\newcommand{\ii}{\mathrm i}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\E}{\mathbf E}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}{\LARGE\bfseries\color{ink} How many critical points\\[2pt] can a spherical harmonic have?\par}\end{center}
\begin{abstract}
Let \(u\) be a real spherical harmonic of degree \(n\ge1\) on \(S^2\) whose critical points are nondegenerate. We show that
their number is \(2m\), where \(m\) is odd and \(2n-1\le m\le n^2-n+1\), and that every such \(m\) occurs. Exactly \(m+1\) of the critical points are local extrema. In particular
\(u\) has at least \(4n-2\) critical points, at least \(2n\) local extrema and at least \(2n-2\) saddles, and these bounds
are sharp. The lower bound compares two dimensions: integration is positive on squares of forms of degree
\(n-1\), but it does not see the equations of the critical points, which have only \(n^2-n+1\) complex solutions up to
scaling. The main theorem is formalized in Lean~4 and was checked with Comparator. The remarks in Section~\ref{sec:remarks} are not formalized, and the explicit examples were checked by a program.
\end{abstract}

\sect{The answer}\label{sec:intro}

How few critical points can a spherical harmonic of degree \(n\) have? Zonal harmonics have whole circles of them, so we
ask for harmonics with nondegenerate critical points.

\begin{theorem}\label{main}
Let \(n\ge1\).
\begin{enumerate}
\item[(a)] Let \(u\ne0\) be a real spherical harmonic of degree \(n\) on \(S^2\) with only nondegenerate critical points. There are \(2m\) of them, where \(m\) is odd and
\begin{equation}\label{range}2n-1\le m\le n^2-n+1 .\end{equation}
Exactly \(m+1\) are local extrema and \(m-1\) are saddles.
\item[(b)] Every odd \(m\) in this range occurs for some \(u\) of degree \(n\).
\item[(c)] If the critical set of a spherical harmonic \(u\ne0\) of degree \(n\) is finite, it has at most \(2(n^2-n+1)\) points.
\end{enumerate}
\end{theorem}

\noindent
So the minimum is \(4n-2\), with at least \(2n\) extrema and at least \(2n-2\) saddles.
\begin{center}\small
\begin{tabular}{@{}lcccccc@{}}\toprule
degree \(n\)&1&2&3&4&5&6\\\midrule
smallest number \(4n-2\)&2&6&10&14&18&22\\
largest number \(2(n^2-n+1)\)&2&6&14&26&42&62\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Background.}
The problem of estimating the number of critical points of spherical harmonics on \(S^2\) appears in the list~\cite{A}.
Gichev~\cite{G} proved the upper bound \(2n^2\) for finite critical sets, constructed harmonics with \(2(n^2-n+1)\)
critical points, and remarked that lower bounds seem to be more difficult. Critical points of a form on the sphere are unit
eigenvectors of the corresponding symmetric tensor. In this language \(n^2-n+1\) is the number of complex eigenvectors of a
generic ternary form of degree \(n\)~\cite{CS}, and Kozhasov~\cite{K} showed that in every dimension all of them can be real,
even for harmonic forms. For \(n=3\) the function is known as the octupolar potential, and it is known that at least five
eigenvalues are real~\cite{GV}. For an arbitrary metric on \(S^2\) Gu and
Yau~\cite{GY} have recently proved that the number of critical points of eigenfunctions tends to infinity with the
eigenvalue. We have not found the lower bound \(4n-2\), or another explicit lower bound in terms of \(n\), in the literature, but the search was limited.

A local question was asked in~\cite{MO}: is the number of critical points in a disc of radius \(1/n^2\) bounded independently of \(n\)? Correia~\cite{Co} answered it in the negative with a harmonic of degree \(2\) that has a whole circle of
critical points. Such critical points are degenerate, so they do not occur in Theorem~\ref{main}. Our results say nothing about nondegenerate critical points in small discs.

\paragraph{The idea.}
Write \(u\) as a harmonic form of degree \(n\) in \(x\in\R^3\). Its critical directions are the common zeros of the three
components of \(\varphi=x\times\nabla u\). These components are harmonic of degree \(n\), so they are orthogonal to all
polynomials of smaller degree. Hence the functional \(F\mapsto\int F\), restricted to forms of degree \(2n-2\), descends to functions on
the set of complex critical directions. The form \(\int g^2\) is positive on the \(n(n+1)/2\)-dimensional space of forms
\(g\) of degree \(n-1\), while there are only \(n^2-n+1\) critical directions. Conjugate pairs contribute nothing to the
signature, so at least \(n(n+1)-(n^2-n+1)=2n-1\) directions are real.

Comparing the dimension of a positive subspace with the number of complex zeros is familiar from cubature
formulas~\cite[Theorem~3.2]{HOS}; Khovanskii~\cite{Kh} counts zeros with signs by a signature. For common zeros of two spherical
harmonics of the same degree this comparison was used in~\cite{CZ}. Here it is applied to the three equations of a critical point.

\sect{Critical directions}\label{sec:directions}

Let \(S=\R[x_1,x_2,x_3]\), and let \(S_d\) be the space of forms of degree \(d\). A real spherical harmonic of degree \(n\) is the restriction to \(S^2\) of a form \(u\in S_n\) with \(\Delta u=0\), and we do not distinguish between them.
For \(u\in S_n\) let
\[\varphi=(\varphi_1,\varphi_2,\varphi_3)=x\times\nabla u .\]
Let \(H\) be the matrix of second derivatives of \(u\) at a point \(x\in S^2\), and for \(v,w\in\R^3\) put
\[h_x(v,w)=v\cdot\bigl(Hw-n\,u(x)\,w\bigr).\]

\begin{lemma}\label{meaning}
Let \(u\in S_n\) and \(x\in S^2\).
\begin{enumerate}
\item[(a)] \(x\) is a critical point of \(u|_{S^2}\) if and only if \(\varphi(x)=0\).
\item[(b)] If \(\lvert w\rvert=1\), the second derivative of \(t\mapsto u(x\cos t+w\sin t)\) at \(t=0\) is \(h_x(w,w)\).
\item[(c)] Let \(x\) be a critical point. The form \(h_x\) is nondegenerate on the tangent plane \(x^\perp\) if and only if no \(w\ne0\) in \(x^\perp\) satisfies \(Hw=n\,u(x)\,w\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) \(x\) is critical if and only if \(\nabla u(x)\) is a multiple of \(x\). (b) The second derivative is \(w\cdot Hw-x\cdot\nabla u(x)\), and \(x\cdot\nabla u(x)=n\,u(x)\) by Euler's formula. (c) If \(x\) is critical, \(\nabla u(x)=n\,u(x)\,x\) and
\(Hx=(n-1)\nabla u(x)\) is a multiple of \(x\). So \(w\mapsto Hw-n\,u(x)\,w\) maps \(x^\perp\) to itself.
\end{proof}

A critical point is called \emph{nondegenerate} if the condition in (c) holds, and a \emph{saddle} if \(h_x\) takes values of both signs on \(x^\perp\). Clearly \(-x\) is critical if \(x\) is. For every polynomial \(F\) let
\[\E[F]=\int_{\R^3}F(x)\,e^{-\lvert x\rvert^2/2}\,\dd x .\]
If \(F\) is a form of degree \(d\), this is its mean value over \(S^2\) times a positive constant that depends only on \(d\).

\begin{lemma}\label{orth}
Let \(u\in S_n\), \(n\ge1\), be harmonic and \(u\ne0\).
\begin{enumerate}
\item[(a)] Each \(\varphi_i\) is a harmonic form of degree \(n\), and \(\E[\varphi_ih]=0\) for every polynomial \(h\) of degree less than \(n\).
\item[(b)] The \(\varphi_i\) do not all vanish.
\item[(c)] \(\E[F^2]>0\) for every polynomial \(F\ne0\).
\end{enumerate}
\end{lemma}
\begin{proof}
The operators \(x_j\partial_k-x_k\partial_j\) commute with the Laplacian, and spherical harmonics of degree \(n\) are
orthogonal to polynomials of smaller degree. If \(\varphi=0\), then \(u\) is constant on \(S^2\), which is impossible for a
nonzero harmonic form of positive degree. (c) is clear.
\end{proof}

\begin{lemma}\label{coprime}
Let \(u\in S_n\), \(n\ge1\), be harmonic and \(u\ne0\). If \(u|_{S^2}\) has finitely many critical points, then \(\varphi_1,\varphi_2,\varphi_3\) have no common factor of positive degree in \(S\).
\end{lemma}
\begin{proof}
Let \(g\) be a common factor of degree \(e\ge1\). It is a form, and \(\varphi_i=g\psi_i\). If \(g\) takes both signs, it vanishes at infinitely many points of \(S^2\), and
all of them are critical. So we may assume \(g\ge0\). Since \(\deg\psi_i=n-e<n\), Lemma~\ref{orth}(a) gives
\(0=\E[\varphi_i\psi_i]=\E[g\psi_i^2]\). Therefore \(\psi_i=0\) for all \(i\), and \(\varphi=0\), a contradiction.
\end{proof}

\begin{lemma}\label{syz}
Let \(u\in S\), and suppose that \(\varphi_1,\varphi_2,\varphi_3\) have no common factor. If \(h\in S^3\) satisfies \(h\cdot\varphi=0\), then
\(h=ax+b\nabla u\) with unique \(a,b\in S\).
\end{lemma}
\begin{proof}
From \(x\cdot\varphi=0\) we get \((h\times x)\times\varphi=x(h\cdot\varphi)-h(x\cdot\varphi)=0\). Two proportional vectors over
a factorial ring, one of which has coprime components, differ by a factor from the ring, so \(h\times x=-b\varphi\) with
\(b\in S\). Hence \((h-b\nabla u)\times x=0\), and the same argument gives \(h-b\nabla u=ax\). Uniqueness holds because
\(x\times\nabla u\ne0\).
\end{proof}

Let \(I=(\varphi_1,\varphi_2,\varphi_3)\subset S\) and \(D=n^2-n+1\). For \(c\in\R^3\) let \(\ell=c\cdot x\), and let \(B\) be the quotient of \(S\) by the ideal generated by \(I\) and \(\ell-1\). We do not distinguish between a polynomial and its image in \(B\).
We call \(c\) \emph{admissible} if
\begin{enumerate}
\item[(i)] \(\dim B=D\);
\item[(ii)] every element of \(B\) is the image of a form of degree \(2n-2\);
\item[(iii)] a form is \(0\) in \(B\) if and only if it lies in \(I\);
\item[(iv)] \(\ell(x)\ne0\) for every critical point \(x\in S^2\).
\end{enumerate}

\begin{lemma}\label{algebra}
Let \(n\ge2\), and let \(u\in S_n\), \(u\ne0\), be harmonic.
\begin{enumerate}
\item[(a)] If \(u|_{S^2}\) has finitely many critical points, there is an admissible \(c\).
\item[(b)] If \(c\) is admissible, there is a linear functional \(\lambda\colon B\to\R\) with \(\lambda(F)=\E[F]\) for all \(F\in S_{2n-2}\).
\item[(c)] If \(c\) is admissible and the critical set is finite, the number of critical points is twice the number of homomorphisms of algebras \(B\to\R\).
\item[(d)] If all critical points are nondegenerate, then for every homomorphism \(\chi\colon B\to\R\) there is an \(s\in B\) with \(\chi(s)\ne0\) and \(sb=0\) for all \(b\in\ker\chi\).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Put \(s_d=\dim S_d=\frac12(d+1)(d+2)\); the last expression also gives \(0\) for \(d=-1,-2\). By Lemmas~\ref{coprime} and~\ref{syz} the sequence
\[0\to S(-n-1)\oplus S(-2n+1)\xrightarrow{(x,\nabla u)}S(-n)^3\xrightarrow{\ \varphi\ }S\to S/I\to0\]
is exact. It gives \(\dim(S/I)_d=s_d-3s_{d-n}+s_{d-n-1}+s_{d-2n+1}\), which equals \(D\) for \(d\ge2n-2\). The length of the
resolution shows that \(S/I\) has positive depth. Thus the ideal of all forms of positive degree is not associated to
\(S/I\), each of the finitely many associated primes contains only a proper subspace of the real linear forms, and a linear
form \(\ell\) outside these subspaces is not a zero divisor. Multiplication by \(\ell\) is injective, hence bijective, from \((S/I)_d\) to \((S/I)_{d+1}\) for \(d\ge2n-2\). Every polynomial is a sum of
forms, so (ii) holds. If \(F\in S_d\) is \(0\) in \(B\), comparing homogeneous components in
\(F\in I+(\ell-1)S\) shows that \(\ell^jF\in I\) for some \(j\), and then \(F\in I\). This is (iii), and (i) follows. If \(\ell\) vanished at a critical point \(x\), then evaluation at \(x\) would vanish on
\(\ell S_d+I_{d+1}=S_{d+1}\), which is absurd.

(b) By (ii) and (iii) we only have to check that \(\E\) vanishes on \(I_{2n-2}=\sum_i\varphi_iS_{n-2}\). This is Lemma~\ref{orth}(a).

(c) The homomorphisms \(B\to\R\) are the evaluations at points \(y\in\R^3\) with \(\varphi(y)=0\) and \(\ell(y)=1\). By (iv) they correspond to the pairs \(\pm x\) of critical points.

(d) Let \(\chi\) be the evaluation at \(y\), and let \(\mathcal N\) be its kernel in \(B\). The linear parts of the relations \(\varphi=0\) and
\(\ell=1\) at \(y\) have only the trivial common solution, because on \(y^\perp\) the derivative of \(\varphi\) is the Hessian
of \(u|_{S^2}\) at \(x=y/\lvert y\rvert\) up to a rotation by a right angle and a nonzero factor, while \(y\) itself is excluded by \(\ell(y)=1\). Therefore \(\mathcal N=\mathcal N^2\), and \(\mathcal N\) is generated by an idempotent \(1-s\).
\end{proof}

\sect{The lower bound}\label{sec:lower}

\begin{lemma}\label{count}
Let \(A\) be a finite-dimensional commutative algebra over \(\R\), and let \(N\) be the number of homomorphisms \(A\to\R\). Suppose that each of them has the property from Lemma~\ref{algebra}(d). Then \(N\le\dim A\) and \(N\equiv\dim A\pmod2\). If \(\lambda\)
is a linear functional on \(A\) and \(V\subset A\) is a subspace with \(\lambda(v^2)>0\) for all \(v\in V\), \(v\ne0\), then \(2\dim V\le\dim A+N\).
\end{lemma}
\begin{proof}
\(A\) is a product of local algebras. By assumption those with residue field \(\R\) are equal to \(\R\), and there are \(N\) of them. Let \(C\) be the product of the others. All residue fields of \(C\) are isomorphic to \(\C\), and by
Hensel's lemma \(C\) contains an element \(j\) with \(j^2=-1\). So \(C\) is a complex vector space, and its real dimension \(\dim A-N\) is even. Let \(T\) be the space of all \(v\in V\cap C\) with \(jv\in V\). For \(v\in T\) we have
\(\lambda(v^2)+\lambda((jv)^2)=0\), so \(v=0\). Since \(V\cap C\) has codimension at most \(N\) in \(V\), and \(jv\in V\) is at most \(\dim A-\dim V\) further conditions, we get \(0=\dim T\ge\dim V-N-(\dim A-\dim V)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}(a) and (c)]
For \(n=1\) there are two critical points, a maximum and a minimum. Let \(n\ge2\), and let the critical set be finite; this is the case if all critical points are nondegenerate. Take \(c\) and \(\lambda\) from Lemma~\ref{algebra}, and let \(2m\) be the number of critical points, so that there are \(m\)
homomorphisms \(B\to\R\). They are linearly independent, so \(m\le\dim B=D\). This is (c).

In (a) we can apply Lemma~\ref{count} to \(A=B\). It gives \(m\le D\) and \(m\equiv D\pmod2\), and \(D\) is odd. Let \(V\) be the image of \(S_{n-1}\) in \(B\). For \(g\in S_{n-1}\) we have \(\lambda(g^2)=\E[g^2]\), which is positive unless \(g=0\). So \(\dim V=\dim S_{n-1}=\frac12n(n+1)\), and \(\lambda\) is
positive on the squares of nonzero elements of \(V\). Hence \(n(n+1)\le D+m\), that is, \(m\ge2n-1\).

A nondegenerate critical point is a local extremum if the quadratic form \(h_x\) is definite on \(x^\perp\), and otherwise a saddle. By the Poincar\'e--Hopf theorem the numbers of extrema and saddles differ by \(\chi(S^2)=2\).
\end{proof}

\sect{The extremal harmonic}\label{sec:sharp}

Let \(P_n\) be the Legendre polynomial and \(Z_n(x)=\lvert x\rvert^nP_n(x_3/\lvert x\rvert)\). The form
\(u=\partial_{x_1}Z_{n+1}\) is harmonic of degree \(n\), and on the sphere
\[u=-x_1\,P_n'(x_3).\]
It is a multiple of the classical real harmonic \(Y_n^{1}\).

\begin{prop}\label{sharp}
For \(n\ge1\) the harmonic of degree \(n\) that is equal to \(-x_1P_n'(x_3)\) on \(S^2\) has only nondegenerate critical points, and there are exactly \(4n-2\) of them.
\end{prop}
\begin{proof}
Put \(z=x_3\), \(g=P_n'\), \(N=n(n+1)\). The critical points satisfy
\[x_1x_2\,g'(z)=0,\qquad x_2\,g(z)=0,\qquad x_1^2g'(z)=z\,g(z).\]
By Legendre's equation \(P_n\) and \(P_n'\) have no common zero, and neither have \(P_n'\) and \(P_n''\). So there are two
families:
\begin{align*}
&x_1=0,\quad P_n'(z)=0; &&\text{at most }2(n-1)\text{ points},\\
&x_2=0,\quad zP_n'(z)=N\,P_n(z); &&\text{at most }2n\text{ points}.
\end{align*}
Together there are at most \(4n-2\). If all of them are nondegenerate, Theorem~\ref{main}(a) shows that there are exactly
\(4n-2\).

In the first family the Hessian has determinant \(-x_2^2g'(z)^2\ne0\). In the second family it is diagonal in the directions
\(e_2\) and \((-z,0,x_1)\), with entries \(g(z)/x_1\) and \((Nx_1^2-1)\,g(z)/x_1\) up to a common sign, and \(g(z)\ne0\). Only
\(Nx_1^2=1\) could cause degeneracy. Suppose this happens; by symmetry let \(z\ge0\). Then \(z^2=1-1/N\ge\frac12\). On
\([-1,1]\) we have \(\lvert P_n\rvert\le1\) and \(\lvert P_n'\rvert\le N/2\). The equation of the family gives
\(P_n(z)=zP_n'(z)/N\le\frac12\). By the mean value theorem
\[1-P_n(z)\le\tfrac N2(1-z)=\frac{N(1-z^2)}{2(1+z)}=\frac1{2(1+z)}<\tfrac12,\]
which is a contradiction.
\end{proof}

\sect{All intermediate values}\label{sec:all}

For \(n\le2\) the range~\eqref{range} contains one number, and Proposition~\ref{sharp} covers it. Let \(n\ge3\). We perturb the
zonal harmonic \(Z_n\). Its critical circles break up, and counting critical points becomes counting zeros of polynomials in
one variable.

\paragraph{The family.}
Let \(P=P_n\), \(n\ge2\). On the sphere put \(z=x_3\), \(x_1+\ii x_2=s\,e^{\ii\phi}\) with \(s=\sqrt{1-z^2}\ge0\). For \(2\le k\le n\) the function \(s^kP^{(k)}(z)\cos k\phi\) is a spherical harmonic of degree \(n\). Put \(p_k(z)=s^kP^{(k)}(z)\). For
\(a=(a_2,\dots,a_n)\in\R^{n-1}\) and a zero \(z\) of \(P'\) let
\[h_a=\sum_{k=2}^n\frac{a_k}k\,p_k(z)\cos k\phi,\qquad
g_{z,a}=\sum_{k=2}^na_k\,p_k(z)\,U_{k-1},\]
where \(U_{k-1}\) is the Chebyshev polynomial with \(\sin\phi\,U_{k-1}(\cos\phi)=\sin k\phi\). Then on the circle of height \(z\)
\begin{equation}\label{restrict}-\partial_\phi h_a=\sin\phi\;g_{z,a}(\cos\phi).\end{equation}
Call a real polynomial \emph{tame} if it has no multiple zeros in \([-1,1]\). We call \(a\) \emph{regular} if for all zeros \(z\) of \(P'\) the polynomial \(g_{z,a}\) is tame and does not vanish at \(\pm1\). Let \(A(a)\) be the number of zeros of all these polynomials in \((-1,1)\).

\begin{lemma}\label{split}
Let \(n\ge2\). If \(a\) is regular, then for all sufficiently small \(\eps\ne0\) the harmonic \(Z_n+\eps h_a\) has only nondegenerate critical points, and there are
\(2n+2A(a)\) of them.
\end{lemma}
\begin{proof}
Let \(u_\eps=P(z)+\eps h_a\) on the sphere. Away from the poles its critical points are the zeros of
\[G_\eps=\bigl(\partial_\phi h_a,\;P'(z)+\eps\,\partial_zh_a\bigr)\]
in the coordinates \((\phi,z)\). For \(\eps=0\) these are the points with \(P'(z)=0\) and \(\sin\phi\,g_{z,a}(\cos\phi)=0\). On each of the \(n-1\) circles
there are two with \(\sin\phi=0\) and two for each zero of \(g_{z,a}\) in \((-1,1)\). Since \(a\) is regular, \(\partial^2_\phi h_a\ne0\) at all
of them. Also \(P''(z)\ne0\), so the Jacobian of \(G_0\) does not vanish there. By the implicit function theorem and compactness, outside any
fixed small neighbourhood of the poles \(G_\eps\) has for small \(\eps\) exactly one zero near each of these points and no others, and its
Jacobian at these zeros is not \(0\). So they are nondegenerate critical points of \(u_\eps\). Near a pole \(Z_n\) has one critical point,
the pole itself, which is nondegenerate, and \(h_a\) vanishes there to second order. So \(u_\eps\) also has only this critical point there.
Altogether there are \(2+\sum_z(2+2A_z)=2n+2A(a)\), where \(A_z\) is the number of zeros of \(g_{z,a}\) in \((-1,1)\).
\end{proof}

By Theorem~\ref{main}(a) the number \(n+A(a)\) is odd for every regular \(a\), so
\begin{equation}\label{parity}A(a)\equiv n-1\pmod 2\qquad\text{for regular }a.\end{equation}

\begin{lemma}\label{legendre}
Let \(n\ge2\).
\begin{enumerate}
\item[(i)] \(P'\) has \(n-1\) different zeros, and they lie in \((-1,1)\). Let \(z\) be one of them, and \(p_k=p_k(z)\). Then \(p_2\ne0\) and \(p_n\ne0\). For \(1\le k<n\) the numbers \(p_k,p_{k+1}\) are not both zero. If \(p_{k+1}=0\), \(1\le k<n\), then \(p_kp_{k+2}<0\).
\item[(ii)] The linear map from \(\R^{n-1}\) to itself that sends \(a\) to the values \(g_{z,a}(1)\), \(P'(z)=0\), is bijective.
\end{enumerate}
\end{lemma}
\begin{proof}
The statement about the zeros is well known. Differentiate Legendre's equation \(k\) times and multiply by \(s^k\). At a zero \(z\) of \(P'\) this gives
\begin{equation}\label{rec}p_{k+2}=2(k+1)\,y\,p_{k+1}-(n-k)(n+k+1)\,p_k,\qquad y=z/s.\end{equation}
Here \(p_1=0\), while \(p_2\ne0\) because the zeros of \(P'\) are simple; and \(P^{(n)}\) is a nonzero constant. If two consecutive
numbers \(p_k,p_{k+1}\) vanished, then by~\eqref{rec} so would all the previous ones down to \(p_2\). The statement about signs is~\eqref{rec}
with the middle term equal to \(0\). This proves (i).

By~\eqref{rec}, \(p_k(z)=p_2(z)\,q_k(y)\) with polynomials \(q_k\) of degree \(k-2\) that do not depend on \(z\). Since \(U_{k-1}(1)=k\), a vector
\(a\) in the kernel satisfies \(\sum_kka_kq_k(y)=0\) for the \(n-1\) values \(y=z/s\). This is a polynomial of degree at most \(n-2\) with \(n-1\) distinct
zeros. So it is zero, and \(a=0\), because the degrees of the \(q_k\) are different.
\end{proof}

\begin{lemma}\label{tame}
Let \((\alpha,\beta)\ne(0,0)\) be real and \(k\ge0\). Then \(\alpha U_k+\beta U_{k+1}\) is tame. If \(\alpha\beta\le0\), then \(\alpha U_k+\beta U_{k+2}\) is tame.
\end{lemma}
\begin{proof}
Let \(m=k+1\) and \(l=m+1\) or \(l=m+2\), and let \(g=\alpha U_{m-1}+\beta U_{l-1}\). A multiple zero \(\cos\phi\) of \(g\) with \(0<\phi<\pi\) would be a
common zero of \(f=\alpha\sin m\phi+\beta\sin l\phi\) and \(f'\). Then
\[0=2\,(l\sin m\phi\cos l\phi-m\cos m\phi\sin l\phi)=(l-m)\sin(m+l)\phi-(m+l)\sin(l-m)\phi.\]
Recall that \(\lvert\sin N\psi\rvert<N\lvert\sin\psi\rvert\) for integers \(N\ge2\) if \(\sin\psi\ne0\). For \(l=m+1\) this excludes the equation
at once. For \(l=m+2\) it leaves only \(\phi=\pi/2\). But \(f(\pi/2)=(\alpha-\beta)\sin(m\pi/2)\) and
\(f'(\pi/2)=(m\alpha-l\beta)\cos(m\pi/2)\). Since \(\alpha\beta\le0\), neither bracket is zero, so \(f\) and \(f'\) do not both vanish.

At \(c=1\) we have \(U_{j-1}(1)=j\) and \(U_{j-1}'(1)=\frac13j(j^2-1)\). If \(g(1)=m\alpha+l\beta=0\), then
\(g'(1)=\frac13m\alpha(m^2-l^2)\ne0\). The point \(c=-1\) is similar, since \(U_{j-1}(-c)=(-1)^{j-1}U_{j-1}(c)\).
\end{proof}

\begin{lemma}\label{steps}
Let \(n\ge3\), \(v\equiv n-1\pmod2\) and \(n-1\le v\le(n-1)^2\). There is a regular \(a\) with \(A(a)=v\).
\end{lemma}
\begin{proof}
Let \(\mathcal T\subset\R^{n-1}\) be the set of all \(a\) for which all \(g_{z,a}\) are tame. For \(a\in\mathcal T\) let \(B(a)\) be the number of zeros of all \(g_{z,a}\) in \([-1,1]\). Simple zeros are stable, so \(\mathcal T\) is open and
\begin{equation}\label{semi}A(a)\le A(b)\le B(b)\le B(a)\qquad\text{for }b\text{ close to }a.\end{equation}
In particular, \(A\) is constant near a regular point. By Lemma~\ref{legendre}(ii) we can use the numbers \(y_z=g_{z,a}(1)\) as coordinates in \(\R^{n-1}\). Since \(P\) is even or odd,
\(g_{-z,a}(c)=(-1)^{n-1}g_{z,a}(-c)\). So a point of \(\mathcal T\) is regular if and only if all its coordinates are different from \(0\), and
\(B-A\) is twice the number of zero coordinates.

Suppose that \(v\) is not a value of \(A\) at a regular point. We claim that \emph{every \(a\in\mathcal T\) has a neighbourhood in which either \(A(b)<v\) for all regular \(b\), or \(A(b)>v\) for all regular \(b\).}
Take a cube around \(a\), with faces parallel to the coordinate hyperplanes, that lies in \(\mathcal T\). Any two regular points of the cube can
be joined by a path in it that changes the coordinates one after another; all vertices of this path are regular. On each
segment at most one coordinate vanishes, at one point \(b\) at most, and \(B(b)=A(b)+2\). Elsewhere \(A\) is locally constant. By~\eqref{semi}
the value of \(A\) changes at \(b\) by at most \(2\). Since all values are \(\equiv v\) by~\eqref{parity} and different from \(v\), it cannot jump over \(v\).

Hence \(\mathcal T\) is the union of two open sets, one for each alternative. They are disjoint, because
regular points are dense. Let \(e_2,\dots,e_n\) be the standard basis, and consider
\begin{align*}
C_k&=\{\alpha e_k+\beta e_{k+1}:\alpha,\beta>0\},&&2\le k<n,\\
K_k&=\{e_k+\delta((1-t)e_{k-1}+te_{k+1}):0\le t\le1\},&&3\le k<n.
\end{align*}
On \(C_k\) the polynomials \(g_{z,a}=\alpha p_kU_{k-1}+\beta p_{k+1}U_k\) are tame by Lemmas~\ref{legendre}(i) and~\ref{tame}. On \(K_k\) they are tame
if \(\delta>0\) is small. Indeed, if \(p_k\ne0\), then \(g_{z,a}\) is a small perturbation of \(p_kU_{k-1}\), which is tame. If \(p_k=0\), then
\(g_{z,a}=\delta((1-t)p_{k-1}U_{k-2}+t\,p_{k+1}U_k)\), and the coefficients have opposite signs by Lemma~\ref{legendre}(i), so that
Lemma~\ref{tame} applies. The segment \(K_k\) meets \(C_{k-1}\) and \(C_k\). Hence the union of all these sets is a connected subset of \(\mathcal T\),
and one of the two alternatives holds on all of it.

But \(C_2\) contains \(e_2+\eta e_3\) for small \(\eta>0\). There \(g_{z,a}(c)\) is close to \(2p_2c\), so it has one zero in \([-1,1]\), which is not
\(\pm1\). This point is regular, and \(A=n-1\le v\). Similarly, \(C_{n-1}\) contains \(\eta e_{n-1}+e_n\), where \(g_{z,a}\) is close to
\(p_nU_{n-1}\) and has \(n-1\) zeros, all in \((-1,1)\). So this point is regular, and \(A=(n-1)^2\ge v\). This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}(b)]
For \(n\ge3\) Lemmas~\ref{steps} and~\ref{split} give a harmonic with
\(2m\) critical points, \(m=n+v\), and these \(m\) are all odd numbers from \(2n-1\) to \(n^2-n+1\).
\end{proof}

The largest value \(2(n^2-n+1)\) is attained already by \(Z_n+\eps\,\mathrm{Re}(x_1+\ii x_2)^n\). This example is due to Gichev~\cite{G}.

\paragraph{Explicit examples (computed, not formalized).}
For small degrees no small parameter is needed. Write \((x,y,z)\) for the coordinates and put \(\rho=x^2+y^2\),
\(w_k=\mathrm{Re}(x+\ii y)^k\). The following harmonic forms have exactly \(2m\) critical points, all of them nondegenerate.
\begin{center}\small
\begin{tabular}{@{}ccl@{}}\toprule
\(n\)&\(m\)&form\\\midrule
3&5&\(2z^3-3z\rho+w_2z\)\\
3&7&\(2z^3-3z\rho-w_3\)\\
4&7&\(8z^4-24z^2\rho+3\rho^2+w_2(6z^2-\rho)\)\\
4&9&\(8z^4-24z^2\rho+3\rho^2+w_2(6z^2-\rho)-2w_3z\)\\
4&11&\(8z^4-24z^2\rho+3\rho^2+3w_3z-w_4\)\\
4&13&\(8z^4-24z^2\rho+3\rho^2-w_3z\)\\\bottomrule
\end{tabular}
\end{center}
The file \code{examples.json} in the project repository contains such a form, with integer coefficients of absolute value at most \(6\) in a natural basis, for every
admissible pair \((n,m)\) with \(n\le6\). The number of real critical directions was computed in rational arithmetic as the signature of a
trace form.

\sect{Remarks (not formalized)}\label{sec:remarks}

\paragraph{Degenerate critical points.}
If the critical set of \(u\ne0\) is finite, then \(\sum_x\lvert\ind_x\nabla u\rvert\ge4n-2\), where the sum is over all critical points. Indeed, let \(B_i\) be the local algebra of \(B\) at a critical point \(x_i\). It is the quotient of the ring of germs at \(x_i\) by the two
partial derivatives of \(u|_{S^2}\), so it is Gorenstein. By the theorem of Eisenbud and Levine~\cite{EL}, a functional \(\lambda_i\) on
\(B_i\) whose form \((b,b')\mapsto\lambda_i(bb')\) is nondegenerate gives a form of signature \(\pm\ind_{x_i}\nabla u\).
A small change of the functional \(\lambda\) from Lemma~\ref{algebra}(b) makes all these local forms nondegenerate, and it remains positive on the squares of the nonzero elements of \(V\). The signature of \(b\mapsto\lambda(b^2)\) is then at least \(2\dim V-D=2n-1\), and the local algebras with residue field \(\C\) contribute
\(0\). So \(\sum_i\lvert\ind_{x_i}\nabla u\rvert\ge2n-1\), and each \(i\) stands for two antipodal points with equal \(\lvert\ind\rvert\).

\paragraph{Eigenvectors of tensors.}
Theorem~\ref{main}(a) says that a traceless symmetric tensor of order \(n\) on \(\R^3\) with nondegenerate eigenvectors has at
least \(2n-1\) real eigenvectors up to scaling. Without the trace condition no such growth is possible. The form
\(x_3\lvert x\rvert^{n-1}\) for odd \(n\) has one pair of critical points.

\paragraph{Higher dimensions.}
The same argument works for a harmonic form of degree \(n\ge3\) in \(d\) variables with finitely many complex critical
directions, all of them simple; the ideal of \(2\times2\) minors of the matrix with rows \(x,\nabla u\) is still
Cohen--Macaulay. There are \(D=((n-1)^d-1)/(n-2)\) directions, and at least \(2\binom{n+d-2}{d-1}-D\) of them are real. For \(d=3\) this is
\(2n-1\). For \(d\ge4\) it is useful only for small \(n\).

\paragraph{A question.}
On \(S^2\) let \(\eth\) be the spin-raising operator, so that critical points are the zeros of \(\eth u\). What is the sharp
lower bound for the number of zeros of \(\eth^ku\), counted with the absolute value of the index, when \(2\le k<n\)? For
\(k=n\) this number is \(2n\), because \(\eth^nu\) is essentially a binary form of degree \(2n\). For complex \(u\) and nondegenerate zeros the bound \(2n\) is proved for \(k=1\) and conjectured for \(k\ge2\) in~\cite{VH}.

\sect{What has been verified in Lean}\label{sec:lean}

The proofs in the folder \code{formal} of the \href{https://github.com/arturfse/math/tree/main/06-critical-points}{project repository} use Lean~4.37.1 and Mathlib. Theorem~\ref{main} and all lemmas and the proposition of
Sections~\ref{sec:directions}--\ref{sec:all} have complete proofs there, without additional axioms. Comparator compared these 20 statements with a separate specification that imports only Mathlib. Six checkers accepted them, and four deliberately
altered specifications were rejected. The comparison ran on macOS without a sandbox. The names in the following table belong to the namespace \code{Crit.Main}.
\begin{center}\small
\begin{tabular}{@{}llll@{}}\toprule
statement&Lean&statement&Lean\\\midrule
Theorem~\ref{main}(a)&\code{critical\_points}&Lemma~\ref{algebra}(c)&\code{characters}\\
Theorem~\ref{main}(b)&\code{all\_values}&Lemma~\ref{algebra}(d)&\code{characters\_simple}\\
Theorem~\ref{main}(c)&\code{upper\_bound}&Lemma~\ref{count}&\code{count\_characters}\\
Lemma~\ref{meaning}&\code{mem\_crit\_iff},&Proposition~\ref{sharp}&\code{extremal}\\
&\code{second\_variation}, \code{nondeg\_iff}&Lemma~\ref{split}&\code{splitting}\\
Lemma~\ref{orth}&\code{orthogonality}&Lemma~\ref{legendre}(i)&\code{legendre\_numbers}\\
Lemma~\ref{coprime}&\code{coprime}&Lemma~\ref{legendre}(ii)&\code{values\_bijective}\\
Lemma~\ref{syz}&\code{syzygies}&Lemma~\ref{tame}&\code{tame\_pairs}\\
Lemma~\ref{algebra}(a)&\code{exists\_frame}&Lemma~\ref{steps}&\code{all\_counts}\\
Lemma~\ref{algebra}(b)&\code{functional}&&\\\bottomrule
\end{tabular}
\end{center}
The formal proofs follow the text with three changes. Mathlib does not contain the Poincar\'e--Hopf theorem, so the difference between the numbers of extrema and saddles is obtained from a winding number that is defined by an integral. In Lemma~\ref{count} the
splitting into local algebras is replaced by an element \(t\) with \((t^2+1)b=0\) for all \(b\) in the common kernel of the homomorphisms \(A\to\R\). And that \(P_n'\) has \(n-1\) zeros in
\((-1,1)\) is deduced from the lower bound of Theorem~\ref{main}(a), applied to the harmonic of Proposition~\ref{sharp}.

The explicit examples in Section~\ref{sec:all} were checked by a program in exact arithmetic and not in Lean. Section~\ref{sec:remarks} is not formalized and is proved only in this text; the first remark there depends on the theorem of Eisenbud and Levine, which Mathlib does not contain. Results quoted from the literature are not formalized either.

\paragraph{Methodology and contact.}
AI assistants developed the proofs, wrote the Lean code, the programs and this text, and ran the checks. The project coordinator chose the direction of
the work and has not verified the proofs. There has been no independent human review. Please report corrections on
\href{https://github.com/arturfse/math/issues}{GitHub}.

\smallskip
\noindent\emph{Project coordination and correspondence:} Artur Arslanov
(\href{https://github.com/arturfse}{\texttt{github.com/arturfse}})

\end{document}